\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={The excess of strength-two covering arrays with v+2 columns grows faster than v^(2/3)},
  pdfauthor={Christopher Nelson}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\CAN}{\mathrm{CAN}}
\newcommand{\CA}{\mathrm{CA}}
\newcommand{\UCA}{\mathrm{UCA}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Nset}{\mathbb{N}}
\newcommand{\Zset}{\mathbb{Z}}
\newcommand{\Rset}{\mathbb{R}}

\title{\textbf{The excess of strength-two covering arrays with $v+2$ columns grows faster than $v^{2/3}$}}
\author{Christopher Nelson\\
\small Multitude Observatory --- Multipass AI LLC\\
\small ORCID: \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
In a strength-two covering array, every pair of distinct columns contains every ordered pair of symbols. With $v$ symbols this requires at least $v^2$ rows. Let $E(v)=\mathrm{CAN}(2,v+2,v)-v^2$ be the least number of additional rows needed for $v+2$ columns. We prove that $E(v)/v^{2/3}$ tends to infinity, with no restrictions on symbol frequencies or repeated rows.

For every real $L\ge 1000$ and positive integer $v$ with $\log_2 v\ge L^{500}$, every such array has more than $v^2+L v^{2/3}$ rows. In particular, $E(v)/v^{2/3}>(\log_2 v)^{1/500}$ once $\log_2 v\ge 1000^{500}$. This threshold is far beyond current tables. The power of $v$ remains $2/3$, and the conjecture $E(v)\ge v-1$ remains open.

The proof compares agreements among rows. On each small set of typical rows we construct a partition that approximates the agreement matrix by class averages. Two estimates for a projected Gram matrix then show that few pairs in the set agree in more than one column. Counting signed triangles converts this local sparsity into a global contradiction while retaining every exceptional row in the matrix products.

We give a self-contained proof in real arithmetic. A public formalization in core Lean~4.9.0 proves the underlying integer theorems, including a logarithmic bound expressed with integer powers. We give the deductions about real powers and limits separately.
\end{abstract}

\section{Introduction and main results}
\label{sec:intro}

\begin{definition}[Strength-two covering array and excess]
Let $N \ge 0$, $k \ge 2$, and $v \ge 1$ be integers. A \emph{strength-two covering array} $\CA(N; 2, k, v)$ is a function
\[
  A : \{1, \dots, N\} \times \{1, \dots, k\} \to \{1, \dots, v\}
\]
such that for every pair of distinct columns $c_1, c_2 \in \{1, \dots, k\}$ ($c_1 \ne c_2$) and every ordered pair of symbols $(a_1, a_2) \in \{1, \dots, v\}^2$, there exists a row index $r \in \{1, \dots, N\}$ with $A(r, c_1) = a_1$ and $A(r, c_2) = a_2$. The rows are indexed: distinct indices $r \ne s$ may carry identical words, and no balance or uniformity constraint is imposed on symbol frequencies within any column.

The \emph{covering array number} $\CAN(2, k, v)$ is the least integer $N \ge 0$ for which a $\CA(N; 2, k, v)$ exists. For $k = v + 2$, we define the \emph{excess}
\[
  E(v) := \CAN(2, v+2, v) - v^2.
\]
\end{definition}

To see that the minimum exists, take one row for each triple $(i,a,b)$ of a column and two symbols. Put $a$ in column $i$ and $b$ elsewhere. These $kv^2$ rows cover every ordered pair. Conversely, two columns alone require $N\ge v^2$.

For $v\ge2$, having $k\ge v+2$ columns forces $N>v^2$. Indeed, at height $v^2$ each pair of columns realizes each symbol pair exactly once. Thus every symbol occurs $v$ times per column, and two distinct rows agree in at most one column. Counting agreements with any fixed row gives $k(v-1)\le v^2-1$, hence $k\le v+1$.

\subsection{Background and prior work}
A covering array is \emph{uniform}, denoted $\UCA(N;2,k,v)$, if each symbol occurs $\lfloor N/v\rfloor$ or $\lceil N/v\rceil$ times in each column. Kokkala et al.~\cite[Corollary~2]{Kokkala2020} proved that a uniform array with $v+2$ columns requires $N\ge v^2+v-1$. Their Conjecture~1 says that whenever a $\CA(N;2,k,v)$ exists, a $\UCA(N;2,k,v)$ exists at the same height. Applying this conjecture at the minimum height with $k=v+2$ would give $E(v)\ge v-1$.

For general arrays with $k\ge v+2$, Stevens, Moura and Mendelsohn proved $\CAN(2,k,v)\ge v^2+3$ for $v\ge4$, as reported in~\cite{Smolen2026} and rule R12 of~\cite{CATools2026}. Smolen~\cite[Corollary~3]{Smolen2026} extended the counting argument of~\cite{Kokkala2020} to arbitrary symbol frequencies and obtained
\[
   \CAN(2,k,v)\ge v^2+\lfloor\sqrt{2v}\rfloor
   \qquad(v\ge3,\ k\ge v+2).
\]
This improves the preceding bound for $v\ge8$.

Two public proofs in the repository \texttt{cbnnexus/covering-array-excess} give unconditional bounds of order $v^{2/3}$ at $k=v+2$.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item The \texttt{weighted-pairs} proof~\cite{ExcessWeightedPairs} establishes $E(v)^3 + 10 v E(v) \ge 4 v^2$ for all $v \ge 4$ without uniformity or distinct-row hypotheses, implying $E(v) > \sqrt[3]{4}\, v^{2/3} - \frac{10}{3\sqrt[3]{4}}\, v^{1/3}$ and $\liminf_{v \to \infty} E(v)/v^{2/3} \ge \sqrt[3]{4} \approx 1.587401$.
  \item The \texttt{light-blocks} proof~\cite{ExcessLightBlocks} compares agreements across nearby rows to raise the limiting constant strictly above $\sqrt[3]{4}$, proving $E(v) > (\sqrt[3]{4} + 10^{-10}) v^{2/3}$ for all $v \ge 10^{48}$.
\end{itemize}
The largest alphabet in the strength-two lower-bound table of~\cite{CATools2026} on December~23, 2026 had $25$ symbols. Neither the light-block bound nor the present result changes any entry.

\subsection{Main results}
We prove that the normalized excess $E(v)/v^{2/3}$ diverges to $+\infty$ unconditionally, with an explicit polylogarithmic rate.

\begin{theorem}[Real-parameter lower bound]
\label{thm:real}
Let $L \ge 1000$ be a real number, and let $v \ge 1$ be an integer satisfying $\log_2 v \ge L^{500}$. Then every strength-two covering array $\CA(N; 2, v+2, v)$ (allowing arbitrary symbol frequencies and coincident indexed rows) satisfies
\[
  N - v^2 > L v^{2/3}.
\]
\end{theorem}

\begin{corollary}[Logarithmic growth and divergence]
\label{cor:divergence}
For every integer $v$ satisfying $\log_2 v \ge 1000^{500}$ (equivalently, $v \ge 2^{10^{1500}}$),
\[
  \frac{E(v)}{v^{2/3}} > (\log_2 v)^{1/500}.
\]
In particular,
\[
  \lim_{v \to \infty} \frac{E(v)}{v^{2/3}} = +\infty.
\]
\end{corollary}

Sections~\ref{sec:identities}--\ref{sec:triangles} give a direct proof in real arithmetic. Section~\ref{sec:lean-bridge} gives a second way to obtain the real statements by rounding from the following integer results, which Lean checks.

\begin{theorem}[Integer theorems verified in core Lean~4.9.0~\cite{ExcessDivergence}]
\label{thm:integer}
Here $\Nset=\{0,1,\dots\}$. Lean represents an indexed array by a function $A : \mathrm{Fin}\,N \to \mathrm{Fin}(v+2) \to \mathrm{Fin}\,v$, where $\mathrm{Fin}\,n$ indexes the integers from $0$ to $n-1$.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{(Array bound, \texttt{DivLean.covering\_array\_divergence})} For all $N, v, L \in \Nset$ with $L \ge 1000$ and $v \ge 2^{L^{499}}$, every strength-two covering array $A$ on $N$ rows, $v+2$ columns, and $v$ symbols satisfies
  \[
    L^3 v^2 < (N - v^2)^3
  \]
  in $\Zset$ (and, since $N \ge v^2$, equivalently in $\Nset$).
  \item \emph{(Minimum and divergence, \texttt{DivLean.can\_spec}, \texttt{DivLean.row\_count}, \texttt{DivLean.divergence})} For every positive integer $v$, there exists a least feasible height $\CAN(2, v+2, v) = v^2 + E(v)$ with $E(v) \in \Nset$. For every $b \in \Nset$, there exists $V \in \Nset$ (explicitly $V = 2^{(b+1000)^{499}}$) such that $b^3 v^2 < E(v)^3$ for all $v \ge V$.
  \item \emph{(Integer logarithmic witness, \texttt{DivLean.log\_witness})} For all $v, k_0 \in \Nset$ with $k_0 \ge 1000$ and $v \ge 2^{k_0^{500}}$, there exists $L \in \Nset$ such that
  \[
    v < 2^{L^{500}} \qquad \text{and} \qquad L^3 v^2 < E(v)^3.
  \]
\end{enumerate}
\end{theorem}

\subsection{Proof overview and notation}
Suppose $E=N-v^2\le L v^{2/3}$ under the hypotheses of Theorem~\ref{thm:real}. We will bound the same sum of positive agreements from above and below. For distinct row indices $r,s$, put $P_{rs}$ equal to the number of columns in which the rows agree, minus one. Put $P_{rr}=1$. Thus two distinct row indices contribute positively exactly when they agree in at least two columns.

A block consists of the rows taking a given symbol in a given column. Coverage relates $P+P^2/v$ to a weighted count of block intersections (Lemma~\ref{lem:matrix-id}). We use this identity on a set $G$ of at least $0.9N$ typical rows, where we can control the contribution of blocks with frequencies close to $v$ (Section~\ref{sec:typical}).

Fix any nonempty $T\subseteq G$ of size at most $L^4v$. By refining a partition of $T$ one column of $P_{T,T}$ at a time, we approximate that matrix by class averages (Lemma~\ref{lem:partition}). After excluding blocks with low excess or high degree in $T$, let $F$ be the incidence matrix of the remaining blocks on $T$. The part of $FF^t$ on positive agreements is still well approximated by class averages. The rest is binary. Comparing two bounds on the squared Frobenius norm left after subtracting class averages makes the binary contribution cancel. This bounds both the number of positive entries of $P_{T,T}$ and the sum of squared degrees of the remaining blocks (Lemma~\ref{lem:gram}).

Finally, for each $r\in G$ we take $T=\{s\in G:P_{rs}>0\}$. Counting signed triangles in two ways bounds the sum of all positive entries of $P$ on $G^2$ by $0.01Nv$. This step keeps all $N$ coordinates in $P^2$, including rows outside $G$. The row sums and positive semidefiniteness of $P+vI$ force the same sum to be at least $0.69Nv$ (Section~\ref{sec:triangles}).

\medskip
\noindent\textbf{Notation.} Throughout, all sums over pairs $(x, y)$ or $(r, s)$ are ordered unless stated otherwise. Unsubscripted norms $\|\cdot\|$ on vectors are Euclidean $\ell_2$ norms; on matrices, $\|\cdot\|_F$ denotes the Frobenius norm ($\|M\|_F^2 = \sum_{i,j} M_{ij}^2$), $\langle M, M' \rangle_F = \sum_{i,j} M_{ij} M'_{ij}$ the Frobenius inner product, and $\|M\|_{\op} = \sup_{\|z\|=1} \|Mz\|$ the operator norm. We write $P^2$ for the matrix product $PP$ and $P_{rs}^2$ for the square of the $(r,s)$ entry. For a matrix $M$, subscripts $M_{T}$ or $M_{T,:}$ restrict to row indices in $T$, and $M_{T, I}$ restricts to rows in $T$ and columns in $I$; in Sections~\ref{sec:partition}--\ref{sec:gram}, $P_T$ denotes the square submatrix $P_{T, T}$, whereas $p_r := P_{r,:} \in \Zset^N$ always denotes the full $r$-th row of $P$ across all $N$ coordinates, viewed as a row vector (so $p_r^t$ is a column vector, and similarly $Y_{r, I}$ is a row vector of length $|I|$). We write $\mathbf{1}_m \in \Rset^m$ for the all-ones column vector and $J := \mathbf{1}_N \mathbf{1}_N^t$ for the $N \times N$ all-ones matrix.

\section{From pair coverage to signed agreements}
\label{sec:identities}

Fix integers $v \ge 1$, $k = v + 2$, and $N \ge 0$, and let $A : \{1,\dots,N\} \times \{1,\dots,k\} \to \{1,\dots,v\}$ be a strength-two covering array. Set $E := N - v^2$.

A \emph{block} is a column-symbol pair $x = (c, a) \in \{1,\dots,k\} \times \{1,\dots,v\}$; there are $kv$ blocks in total. We write $x \in r$ if row $r \in \{1,\dots,N\}$ takes symbol $a$ in column $c$, and denote by $|x| := |\{r : x \in r\}|$ the frequency of $x$ and by $|x \cap y| := |\{r : x \in r \text{ and } y \in r\}|$ the co-occurrence count of two blocks $x, y$. Let $B \in \{0,1\}^{N \times kv}$ be the binary row-block incidence matrix defined by $B_{rx} = 1$ if $x \in r$ and $B_{rx} = 0$ otherwise.

Define the \emph{block excess} $e_x := |x| - v$ for each block $x$, and for blocks $x, y$ in distinct columns define the \emph{cell excess} $d_{xy} := |x \cap y| - 1$. By strength-two coverage, $|x \cap y| \ge 1$, so $d_{xy} \ge 0$. Fixing a block $x$ in column $c$ and any other column $c' \ne c$, every row containing $x$ has a unique symbol in column $c'$, so
\[
  v + e_x = |x| = \sum_{y \text{ in } c'} |x \cap y| = \sum_{y \text{ in } c'} (1 + d_{xy}) = v + \sum_{y \text{ in } c'} d_{xy}.
\]
Consequently, for every block $x$ and every column $c'$ not containing $x$,
\begin{equation}
  \sum_{y \text{ in } c'} d_{xy} = e_x.
  \label{eq:cell-sum}
\end{equation}
In particular, $e_x \ge 0$, $0 \le d_{xy} \le \min(e_x, e_y)$ across distinct columns, and summing $|x| = v + e_x$ over the $v$ blocks in a single column $c$ gives $N = v^2 + \sum_{x \text{ in } c} e_x$, hence
\begin{equation}
  \sum_{x \text{ in } c} e_x = E \qquad \text{for every column } c \in \{1,\dots,k\},
  \label{eq:col-excess}
\end{equation}
and $E \ge 0$ (so $N \ge v^2$).

Define the symmetric $kv \times kv$ excess matrix $D$ by
\[
  D_{xy} := \begin{cases}
    e_x & \text{if } x = y,\\
    d_{xy} & \text{if } x, y \text{ lie in distinct columns},\\
    0 & \text{if } x \ne y \text{ lie in the same column}.
  \end{cases}
\]
By~\eqref{eq:cell-sum}, every column $y$ of $D$ satisfies
\begin{equation}
  0 \le D_{xy} \le e_y \quad \text{for all } x, \qquad \text{and} \qquad \sum_x D_{xy} = e_y + (k - 1) e_y = k e_y.
  \label{eq:D-colsum}
\end{equation}

Let $m := B B^t \in \Zset^{N \times N}$, so $m_{rs}$ is the number of columns in which indexed rows $r$ and $s$ agree (with $m_{rr} = k = v+2$). Define the symmetric \emph{signed agreement matrix} $P \in \Zset^{N \times N}$ and the matrix $Y \in \Zset^{N \times kv}$ by
\[
  P := m - J - vI, \qquad Y := B D.
\]
Then $P_{rr} = (v+2) - 1 - v = 1$, and $P_{rs} = m_{rs} - 1 \ge -1$ for $r \ne s$. In particular, the only negative value an entry of $P$ can take is $-1$, occurring exactly when $r \ne s$ and $m_{rs} = 0$.

For each row index $r \in \{1,\dots,N\}$, note that distinct blocks $x \ne y$ with $x, y \in r$ automatically belong to distinct columns. Define the row weights
\[
  h_r := \sum_{x \in r} e_x, \qquad R_r := \sum_{\substack{x, y \in r \\ x \ne y}} d_{xy}, \qquad b_r := \sum_{\substack{x, y \in r \\ x \ne y}} \frac{d_{xy}}{1 + d_{xy}}.
\]
Note also that for every row $r$ and block $y$, since $0 \le D_{xy} \le e_x$ for all $x$,
\begin{equation}
  0 \le Y_{ry} = \sum_{x \in r} D_{xy} \le \sum_{x \in r} e_x = h_r.
  \label{eq:Y-entry}
\end{equation}

\begin{lemma}[Moment and Cauchy bounds]
\label{lem:moments}
For every $\CA(N; 2, k, v)$ with $k = v+2$ and $E = N - v^2$,
\[
  \sum_{r=1}^N h_r \le k(v + E) E, \qquad \sum_{r=1}^N b_r = k(k - 1) E,
\]
and for every row index $r \in \{1, \dots, N\}$,
\[
  R_r^2 \le b_r (R_r + h_r^2) \qquad \text{and hence} \qquad R_r \le b_r + h_r \sqrt{b_r}.
\]
\end{lemma}

\begin{proof}
Charging each block $x$ to the $|x| = v + e_x$ rows containing it and using $e_x \le E$ from~\eqref{eq:col-excess} gives
\[
  \sum_{r=1}^N h_r = \sum_x |x| e_x = \sum_x (v + e_x) e_x \le (v + E) \sum_x e_x = k(v + E) E.
\]
Similarly, charging each ordered pair $(x, y)$ of blocks in distinct columns to the $|x \cap y| = 1 + d_{xy}$ rows containing both and applying~\eqref{eq:cell-sum}--\eqref{eq:col-excess} gives
\[
  \sum_{r=1}^N b_r = \sum_{\substack{c_1 \ne c_2}} \sum_{x \text{ in } c_1} \sum_{y \text{ in } c_2} (1 + d_{xy}) \frac{d_{xy}}{1 + d_{xy}} = \sum_{c_1 \ne c_2} \sum_{x \text{ in } c_1} e_x = k(k - 1) E.
\]
For a fixed row $r$, write each summand of $R_r$ as $\sqrt{d_{xy}/(1 + d_{xy})} \cdot \sqrt{d_{xy}(1 + d_{xy})}$. Cauchy--Schwarz over ordered pairs $x \ne y \in r$ yields
\[
  R_r^2 \le \left(\sum_{x \ne y \in r} \frac{d_{xy}}{1 + d_{xy}}\right)\left(\sum_{x \ne y \in r} (d_{xy} + d_{xy}^2)\right) = b_r \left(R_r + \sum_{x \ne y \in r} d_{xy}^2\right).
\]
Since $0 \le d_{xy} \le \min(e_x, e_y)$, we have $d_{xy}^2 \le e_x e_y$, so $\sum_{x \ne y \in r} d_{xy}^2 \le \sum_{x, y \in r} e_x e_y = h_r^2$, giving $R_r^2 \le b_r(R_r + h_r^2)$. Completing the square for $R_r \ge 0$ yields
\[
  \left(R_r - \frac{b_r}{2}\right)^2 \le \frac{b_r^2}{4} + b_r h_r^2 \le \left(\frac{b_r}{2} + h_r \sqrt{b_r}\right)^2,
\]
and taking square roots gives $R_r \le b_r + h_r \sqrt{b_r}$.
\end{proof}

\begin{lemma}[Row identities and quadratic matrix identity]
\label{lem:matrix-id}
For every row index $r \in \{1, \dots, N\}$,
\begin{equation}
  \sum_{s \ne r} m_{rs}(m_{rs} - 1) = R_r, \qquad
  \sum_{s=1}^N P_{rs} = v - E + h_r, \qquad
  \sum_{s=1}^N P_{rs}^2 = R_r - v + 2 + E - h_r.
  \label{eq:row-ids}
\end{equation}
Moreover, for all $r, s \in \{1, \dots, N\}$,
\begin{equation}
  P_{rs} + \frac{(P^2)_{rs}}{v} = \frac{1}{v} \sum_y Y_{ry} B_{sy} + \frac{2 + E - h_r - h_s}{v}.
  \label{eq:matrix-id}
\end{equation}
\end{lemma}

\begin{proof}
For a fixed row $r$ and an ordered pair of distinct blocks $x \ne y \in r$, there are $|x \cap y| - 1 = d_{xy}$ rows $s \ne r$ containing both $x$ and $y$. Summing over $x \ne y \in r$ counts each row $s \ne r$ with weight $m_{rs}(m_{rs} - 1)$, giving the first identity in~\eqref{eq:row-ids}.

Next, counting agreements with row $r$ block by block gives
\begin{equation}
  \sum_{s=1}^N m_{rs} = \sum_{x \in r} |x| = \sum_{x \in r} (v + e_x) = k v + h_r.
  \label{eq:m-rowsum}
\end{equation}
Since $P = m - J - vI$, $k = v+2$, and $N = v^2 + E$,
\[
  \sum_{s=1}^N P_{rs} = (k v + h_r) - N - v = (v^2 + 2v + h_r) - (v^2 + E) - v = v - E + h_r.
\]
For the squared row sum, separate $s = r$ (where $P_{rr}^2 = 1$) from $s \ne r$ (where $P_{rs}^2 = (m_{rs} - 1)^2 = m_{rs}(m_{rs} - 1) - m_{rs} + 1$). Using $\sum_{s \ne r} m_{rs} = k v + h_r - m_{rr} = k v + h_r - k$,
\begin{align*}
  \sum_{s=1}^N P_{rs}^2
  &= 1 + R_r - (k v + h_r - k) + (N - 1)\\
  &= R_r - (v^2 + 2v) - h_r + (v + 2) + (v^2 + E)
   = R_r - v + 2 + E - h_r,
\end{align*}
which proves~\eqref{eq:row-ids}.

For~\eqref{eq:matrix-id}, let $J_{\mathrm{cross}} \in \{0,1\}^{kv \times kv}$ be the matrix with $(J_{\mathrm{cross}})_{xy} = 1$ when $x$ and $y$ lie in distinct columns and $0$ otherwise. Checking diagonal, same-column off-diagonal, and cross-column entries directly gives
\[
  B^t B = v I_{kv} + D + J_{\mathrm{cross}}.
\]
Multiplying on the left by $B$ and on the right by $B^t$, and noting that $(B J_{\mathrm{cross}} B^t)_{rs} = k(k - 1)$ for all $r, s$ because each row contains one block per column, yields
\[
  m^2 = B (B^t B) B^t = v m + B D B^t + k(k - 1) J.
\]
Now expand $P^2 = (m - J - vI)^2$ using $J^2 = N J$ and $(mJ)_{rs} = (Jm)_{sr} = k v + h_r$ from~\eqref{eq:m-rowsum}:
\begin{align*}
  P^2
  &= m^2 - mJ - Jm - 2vm + NJ + 2vJ + v^2 I\\
  &= B D B^t - v(m - J - vI) + \bigl(k(k - 1) + N + v\bigr) J - mJ - Jm.
\end{align*}
Since $m - J - vI = P$, evaluating the $(r, s)$ entry gives
\[
  v P_{rs} + (P^2)_{rs} = (B D B^t)_{rs} + k(k - 1) + N + v - 2kv - h_r - h_s.
\]
Substituting $k = v + 2$ and $N = v^2 + E$ simplifies the scalar terms:
\[
  (v+2)(v+1) + (v^2 + E) + v - 2(v+2)v = (2v^2 + 4v + 2 + E) - (2v^2 + 4v) = 2 + E.
\]
Since $(B D B^t)_{rs} = (Y B^t)_{rs} = \sum_y Y_{ry} B_{sy}$, dividing by $v$ gives~\eqref{eq:matrix-id}.
\end{proof}

\section{Typical rows and light-block errors}
\label{sec:typical}

From this point through Section~\ref{sec:triangles}, we work under the standing contradiction hypothesis of Theorem~\ref{thm:real}.

\medskip
\noindent\textbf{Standing assumption.} Fix a real number $L \ge 1000$, an integer $v \ge 1$ with $\log_2 v \ge L^{500}$, and a strength-two covering array $A$ of height $N$ on $k = v + 2$ columns and $v$ symbols. Put $q := v^{1/3}$ and assume for contradiction that
\[
  E = N - v^2 \le L q^2.
\]
\medskip

Let us record the elementary parameter inequalities implied by this assumption. Since $2^L > L$ for all real $L \ge 1000$, we have $\log_2 L < L$, so
\[
  300000 \log_2 L < 300000 L < L^3 \le L^{500} \le \log_2 v = 3 \log_2 q,
\]
and hence
\begin{equation}
  q \ge L^{100000}.
  \label{eq:q-large}
\end{equation}
Consequently $v = q^3 \ge L^{300000} > 2$, so $k = v + 2 \le 2v$. Also $0 \le E \le L q^2 = (L/q) v \le L^{-99999} v < v$, whence
\begin{equation}
  v^2 \le N \le 2v^2, \qquad k \le 2v, \qquad v + E \le 2v.
  \label{eq:coarse}
\end{equation}

Define the first typical subset of row indices
\[
  G_0 := \{r \in \{1,\dots,N\} : h_r \le L^2 q^2 \text{ and } b_r \le L^2 q^2\}.
\]
By Lemma~\ref{lem:moments} and~\eqref{eq:coarse}, both $\sum_r h_r$ and $\sum_r b_r$ are at most $(2v)(2v)(L q^2) = 4 v^2 L q^2 \le 4 N L q^2$. By Markov's inequality, each condition fails on at most $4 N / L$ rows, so at most $8 N / L$ rows are excluded from $G_0$.

For every $r \in G_0$, Lemma~\ref{lem:moments} yields $R_r \le L^2 q^2 + (L^2 q^2)(L q) = L^3 v + L^2 q^2$. Using~\eqref{eq:row-ids}, $h_r \ge 0$, $E \le L q^2$, and $L^2 q^2 + L q^2 + 2 \le 2 L^2 q^2 + 2 < v$ (since $v = q^3$ and $q \ge L^{100000}$), we obtain
\[
  \|p_r\|^2 = \sum_{s=1}^N P_{rs}^2 = R_r - v + 2 + E - h_r \le L^3 v + L^2 q^2 + L q^2 + 2 - v \le L^3 v \le L^4 v.
\]
Since every entry $P_{rs}$ is an integer, $|P_{rs}| \le P_{rs}^2$, and therefore
\begin{equation}
  \sum_{s=1}^N |P_{rs}| \le \|p_r\|^2 \le L^4 v \qquad \text{for all } r \in G_0,
  \label{eq:row-l2}
\end{equation}
where the sum and norm include all $N$ coordinates (including those outside $G_0$).

Define the centered incidence matrix $X := B - \frac{1}{v} \mathbf{1}_N \mathbf{1}_{kv}^t \in \Rset^{N \times kv}$. Since $B \mathbf{1}_{kv} = k \mathbf{1}_N$, $\mathbf{1}_{kv}^t \mathbf{1}_{kv} = kv$, and $k = v+2$, we have the exact identity
\begin{equation}
  X X^t = B B^t - \frac{2k}{v} J + \frac{kv}{v^2} J = m - \left(1 + \frac{2}{v}\right) J = vI + P - \frac{2}{v} J.
  \label{eq:XXt}
\end{equation}
For any vector $z \in \Rset^{G_0}$, using $2|z_r z_s| \le z_r^2 + z_s^2$, symmetry of $P$, and~\eqref{eq:row-l2} gives
\begin{align*}
  \|X_{G_0}^t z\|^2
  &= v\|z\|^2 + \sum_{r, s \in G_0} P_{rs} z_r z_s - \frac{2}{v} \left(\sum_{r \in G_0} z_r\right)^2\\
  &\le v\|z\|^2 + \sum_{r, s \in G_0} |P_{rs}| \frac{z_r^2 + z_s^2}{2}
   = v\|z\|^2 + \sum_{r \in G_0} z_r^2 \sum_{s \in G_0} |P_{rs}|
   \le (v + L^4 v)\|z\|^2 \le 2 L^4 v \|z\|^2.
\end{align*}
Since $\|X_{G_0}\|_{\op} = \|X_{G_0}^t\|_{\op}$, it follows that
\begin{equation}
  \|X_{G_0}\|_{\op}^2 \le 2 L^4 v.
  \label{eq:X-op}
\end{equation}

Now put $a := q / L^{2200}$ (note $a \ge L^{97800} > 1$ by~\eqref{eq:q-large}). For each of the three cutoffs
\[
  c_0 \in \{a,\; L^{22} q,\; L^{80} q\},
\]
define the block set $I(c_0) := \{y : e_y \le c_0\}$. By~\eqref{eq:D-colsum}, each column $y \in I(c_0)$ of $D$ has entries in $[0, e_y]$ summing to $k e_y$, so $\sum_x D_{xy}^2 \le e_y \sum_x D_{xy} = k e_y^2$. Summing over $y \in I(c_0)$ and using~\eqref{eq:col-excess} gives
\[
  \sum_{y \in I(c_0)} e_y^2 \le c_0 \sum_{y \in I(c_0)} e_y \le k E c_0, \qquad
  \|D_{:, I(c_0)}\|_F^2 \le k \sum_{y \in I(c_0)} e_y^2 \le k^2 E c_0.
\]
Writing $Y_{G_0, I(c_0)} = X_{G_0} D_{:, I(c_0)} + \frac{1}{v} \mathbf{1}_{G_0} (\mathbf{1}_{kv}^t D_{:, I(c_0)})$, using $\|M_1 + M_2\|_F^2 \le 2\|M_1\|_F^2 + 2\|M_2\|_F^2$, applying~\eqref{eq:X-op} to each column of $D_{:, I(c_0)}$, and noting that entry $(r, y)$ of the second matrix is $k e_y / v$ by~\eqref{eq:D-colsum}, we obtain
\begin{align*}
  \sum_{r \in G_0, \, y \in I(c_0)} Y_{ry}^2
  &\le 2 \|X_{G_0}\|_{\op}^2 \|D_{:, I(c_0)}\|_F^2 + 2 |G_0| \left(\frac{k}{v}\right)^2 \sum_{y \in I(c_0)} e_y^2\\
  &\le 4 L^4 v k^2 E c_0 + 2 N \left(\frac{k}{v}\right)^2 k E c_0.
\end{align*}
Using~\eqref{eq:coarse}, $E \le L q^2$, and $v q^2 = v^2 / q$ (as $v = q^3$), the first term is at most $4 L^4 v (4 v^2) (L q^2) c_0 = 16 L^5 v^4 (c_0 / q) \le 16 L^5 N v^2 (c_0 / q)$, and the second term is at most $2 N \cdot 4 \cdot (2v) (L q^2) c_0 = 16 L N v^2 (c_0 / q) \le 16 L^5 N v^2 (c_0 / q)$. Thus
\[
  \sum_{r \in G_0, \, y \in I(c_0)} Y_{ry}^2 \le 32 L^5 N v^2 \frac{c_0}{q}.
\]

Define the typical row set $G \subseteq G_0$ to consist of all $r \in G_0$ satisfying
\begin{equation}
  \|Y_{r, I(c_0)}\| \le L^5 v \sqrt{\frac{c_0}{q}} \qquad \text{for all } c_0 \in \{a,\; L^{22} q,\; L^{80} q\}.
  \label{eq:Y-cut}
\end{equation}
By Markov's inequality on $\|Y_{r, I(c_0)}\|^2$, each of the three cutoffs removes at most $32 L^{-5} N$ rows, so at most $96 L^{-5} N$ rows are removed from $G_0$. Combined with the $8 N / L$ rows lost in passing to $G_0$, we have
\begin{equation}
  |G| \ge \left(1 - \frac{8}{L} - \frac{96}{L^5}\right) N \ge 0.9 N.
  \label{eq:G-size}
\end{equation}

Call a block $x$ \emph{light} if $e_x \le a$ and \emph{non-light} if $e_x > a$. From here through Section~\ref{sec:triangles}, reuse $A$ for the column submatrix of $B$ consisting of all non-light blocks, and put $j := A A^t \in \Zset^{N \times N}$, so $j_{rs}$ counts the non-light blocks shared by rows $r$ and $s$, while $m_{rs} - j_{rs}$ counts the light blocks shared by $r$ and $s$.

\begin{lemma}[Non-light degree and light-block agreement bound]
\label{lem:light}
Put $M := L^{2202} q$. For every row index $r \in G$, we have $j_{rr} \le M$,
\begin{equation}
  \sum_{s \ne r} (m_{rs} - j_{rs})(m_{rs} - 1) \le (1 + a) b_r,
  \label{eq:light-mixed}
\end{equation}
and
\begin{equation}
  \sum_{\substack{s \ne r \\ P_{rs} > 0}} (m_{rs} - j_{rs})^2 \le 4 L^2 q^2 a.
  \label{eq:light-sq}
\end{equation}
\end{lemma}

\begin{proof}
Every non-light block $x \in r$ has $e_x > a$, so $a j_{rr} \le \sum_{x \in r} e_x = h_r \le L^2 q^2$, giving $j_{rr} \le L^2 q^2 / a = L^{2202} q = M$.

Now count triples $(s, x, y)$ with $s \ne r$, $x, y \in r \cap s$, $x \ne y$, and $x$ light. Fixing $s \ne r$ first gives $m_{rs} - j_{rs}$ choices for the light block $x \in r \cap s$ and $m_{rs} - 1$ choices for $y \in (r \cap s) \setminus \{x\}$. Fixing $(x, y)$ first gives $|x \cap y| - 1 = d_{xy}$ choices for $s \ne r$. Since $x$ is light, $d_{xy} \le e_x \le a$, so $1 + d_{xy} \le 1 + a$ and $d_{xy} \le (1 + a) d_{xy}/(1 + d_{xy})$. Hence
\[
  \sum_{s \ne r} (m_{rs} - j_{rs})(m_{rs} - 1)
  = \sum_{\substack{x \in r \text{ light} \\ y \in r,\; y \ne x}} d_{xy}
  \le (1 + a) \sum_{\substack{x, y \in r \\ x \ne y}} \frac{d_{xy}}{1 + d_{xy}}
  = (1 + a) b_r,
\]
proving~\eqref{eq:light-mixed}. For $s \ne r$ with $P_{rs} > 0$, we have $m_{rs} = 1 + P_{rs} \ge 2$, whence $0 \le m_{rs} - j_{rs} \le m_{rs} \le 2(m_{rs} - 1)$ and therefore $(m_{rs} - j_{rs})^2 \le 2(m_{rs} - j_{rs})(m_{rs} - 1)$. Summing over $s \ne r$ with $P_{rs} > 0$ and using~\eqref{eq:light-mixed}, $1 + a \le 2a$, and $b_r \le L^2 q^2$ yields~\eqref{eq:light-sq}.
\end{proof}

\section{One-partition approximation on small subsets}
\label{sec:partition}

Throughout Sections~\ref{sec:partition} and~\ref{sec:gram}, fix an arbitrary nonempty subset $T \subseteq G$ of row indices with $t := |T| \le L^4 v$. Write $P_T := P_{T, T}$ for the square $t \times t$ submatrix (while $p_r = P_{r,:}$ retains all $N$ coordinates).

We record three immediate norm bounds on $T$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item By~\eqref{eq:row-l2}, $\|P_T\|_F^2 = \sum_{r \in T} \sum_{s \in T} P_{rs}^2 \le \sum_{r \in T} \|p_r\|^2 \le t L^4 v \le (L^4 v)^2$, so $\|P_T\|_F \le L^4 v$.
  \item For $j_{TT}$, every off-diagonal entry satisfies $0 \le j_{rs} \le m_{rs} = 1 + P_{rs}$, while every diagonal entry satisfies $0 \le j_{rr} \le M < 2 + M = (J_{TT} + P_T + M I_T)_{rr}$. Since $J_{TT} + P_T + M I_T$ is entrywise nonnegative, the triangle inequality gives
  \[
    \|j_{TT}\|_F \le \|J_{TT} + P_T + M I_T\|_F \le t + \|P_T\|_F + M \sqrt{t} \le 3 L^4 v,
  \]
  using $M \sqrt{t} \le L^{2202} q \cdot L^2 q^{3/2} = L^{2204} q^{5/2} \le L^4 q^3 = L^4 v$ by~\eqref{eq:q-large}.
  \item Since $B_T B_T^t = m_{TT} = v I_T + P_T + J_{TT}$, for every $z \in \Rset^T$,
  \[
    \|B_T^t z\|^2 = v\|z\|^2 + z^t P_T z + \left(\sum_{s \in T} z_s\right)^2 \le (v + L^4 v + t)\|z\|^2 \le 3 L^4 v \|z\|^2,
  \]
  bounding $z^t P_T z \le L^4 v \|z\|^2$ as in~\eqref{eq:X-op} and $(\sum_{s \in T} z_s)^2 \le t \|z\|^2$. Hence $\|B_T\|_{\op} \le 2 L^2 \sqrt{v}$.
\end{itemize}

For $H \in \{L^{22}, L^{80}\}$, define the intermediate non-light block set
\[
  I_H := \{y : a < e_y \le H q\}.
\]

\begin{lemma}[Truncated agreement decomposition]
\label{lem:decomp}
For $H \in \{L^{22}, L^{80}\}$ and every row index $r \in G$, the column vector $P_{T, r} \in \Zset^T$ satisfies
\begin{equation}
  P_{T, r} = A_{T, I_H} \left(\frac{Y_{r, I_H}}{v}\right)^t - \left(\frac{P_{T, :}}{\sqrt{v}}\right)\left(\frac{p_r}{\sqrt{v}}\right)^t + e,
  \label{eq:decomp}
\end{equation}
where the error vector $e \in \Rset^T$ obeys
\[
  \|e\| \le \frac{L^4}{H} \sqrt{t} + L^{-1000} \sqrt{v}.
\]
\end{lemma}

\begin{proof}
By symmetry of $P$, entry $s \in T$ of~\eqref{eq:matrix-id} reads
\[
  P_{sr} = \frac{1}{v} \sum_y B_{sy} Y_{ry} - \frac{1}{v} \langle p_s, p_r \rangle + \frac{2 + E - h_r - h_s}{v}.
\]
Partition the block sum into $y \in I_H$ (where $B_{sy} = A_{sy}$), high-frequency blocks $I_{\mathrm{hi}} := \{y : e_y > Hq\}$, and light blocks $I(a) = \{y : e_y \le a\}$. The error $e$ is the sum of three vectors:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
  \item \emph{High-frequency blocks.} By~\eqref{eq:Y-entry}, $0 \le Y_{ry} \le h_r$. Since each $y \in s \cap I_{\mathrm{hi}}$ satisfies $1 < e_y / (Hq)$, entry $s$ is bounded by
  \[
    0 \le \frac{1}{v} \sum_{y \in I_{\mathrm{hi}}} B_{sy} Y_{ry} \le \frac{h_r}{v} \cdot \frac{h_s}{H q} \le \frac{(L^2 q^2)^2}{H q v} = \frac{L^4}{H}.
  \]
  Hence this vector has Euclidean norm at most $(L^4 / H)\sqrt{t}$.
  \item \emph{Light blocks.} The vector $\frac{1}{v} B_{T, I(a)} Y_{r, I(a)}^t$ has norm at most
  \[
    \frac{1}{v} \|B_T\|_{\op} \|Y_{r, I(a)}\| \le \frac{1}{v} \cdot 2 L^2 \sqrt{v} \cdot L^5 v \sqrt{\frac{a}{q}} = 2 L^7 L^{-1100} \sqrt{v} = 2 L^{-1093} \sqrt{v},
  \]
  using~\eqref{eq:Y-cut} with $c_0 = a = q / L^{2200}$.
  \item \emph{Scalar term.} Since $0 \le h_r, h_s \le L^2 q^2$ and $0 \le E \le L q^2$, we have $|2 + E - h_r - h_s| \le 5 L^2 q^2$, so each entry is at most $5 L^2 / q$ in magnitude, contributing norm at most $(5 L^2 / q)\sqrt{t} \le 5 L^4 q^{-1} \sqrt{v} \le 5 L^{-99996} \sqrt{v}$ by~\eqref{eq:q-large}.
\end{enumerate}
Since $2 L^{-1093} + 5 L^{-99996} \le L^{-1000}$, the triangle inequality gives the claimed bound on $\|e\|$.
\end{proof}

\begin{lemma}[Partition lemma]
\label{lem:partition}
There exists a partition of the index set $T$ into at most $q^{1/100}$ nonempty classes such that the associated class-averaging operator $Q$ satisfies
\begin{equation}
  \|(I - Q) P_T\|_F \le L^{-68} v.
  \label{eq:partition}
\end{equation}
\end{lemma}

\begin{proof}
Set $H := L^{80}$ and form the block matrix $U := [\, A_{T, I_H} \;\; P_{T, :}/\sqrt{v} \,]$. For each $r \in T$, define the column vector
\[
  u_r := \begin{pmatrix} (Y_{r, I_H}/v)^t \\ -(p_r/\sqrt{v})^t \end{pmatrix},
\]
so that by Lemma~\ref{lem:decomp}, column $z := P_{T, r}$ of $P_T$ has the form $z = U u_r + e_r$ with
\[
  \|e_r\| \le L^{-76} \sqrt{t} + L^{-1000} \sqrt{v} \le (L^{-74} + L^{-1000}) \sqrt{v} \le 2 L^{-74} \sqrt{v}.
\]
By~\eqref{eq:Y-cut} with $c_0 = L^{80} q$ and~\eqref{eq:row-l2},
\[
  \|u_r\|^2 = \frac{\|Y_{r, I_H}\|^2}{v^2} + \frac{\|p_r\|^2}{v} \le (L^5 \cdot L^{40})^2 + L^4 = L^{90} + L^4 \le 4 L^{90},
\]
so $\|u_r\| \le 2 L^{45}$.

Put $K := U U^t = A_{T, I_H} A_{T, I_H}^t + (P_{T,:}/\sqrt{v})(P_{T,:}/\sqrt{v})^t$. The first summand lies entrywise between $0$ and $j_{TT}$, so its Frobenius norm is at most $\|j_{TT}\|_F \le 3 L^4 v$. For any matrix $W$ with rows $w_i$, Cauchy--Schwarz gives $\|W W^t\|_F^2 = \sum_{i,j} \langle w_i, w_j \rangle^2 \le \sum_{i,j} \|w_i\|^2 \|w_j\|^2 = \|W\|_F^4$, hence $\|W W^t\|_F \le \|W\|_F^2$. Applying this to $W = P_{T,:}/\sqrt{v}$ gives
\[
  \left\| \left(\frac{P_{T,:}}{\sqrt{v}}\right)\left(\frac{P_{T,:}}{\sqrt{v}}\right)^t \right\|_F
  \le \frac{1}{v} \sum_{s \in T} \|p_s\|^2 \le t L^4 \le L^8 v.
\]
Hence $\|K\|_F \le 3 L^4 v + L^8 v \le 2 L^8 v$, and therefore $\|K\|_F^2 \le 4 L^{16} v^2 \le L^{17} v^2$.

Every entry $s \in T$ of $U u_r$ obeys
\[
  |(U u_r)_s|
  \le \frac{1}{v} \sum_{y \in s \cap I_H} Y_{ry} + \frac{|\langle p_s, p_r \rangle|}{v}
  \le \frac{j_{ss} h_r}{v} + \frac{\|p_s\|\|p_r\|}{v}
  \le \frac{M L^2 q^2}{v} + L^4 = L^{2204} + L^4 \le L^{2205},
\]
using~\eqref{eq:Y-entry}, Lemma~\ref{lem:light}, and~\eqref{eq:row-l2}.

We now construct the partition iteratively, starting from the trivial partition of $T$ into one class. For any partition $\mathcal{P}$ of $T$, its averaging operator $Q$ replaces each entry in a class $U_0 \in \mathcal{P}$ by the arithmetic mean over $U_0$; thus $Q$ is a symmetric orthogonal projection ($Q^t = Q = Q^2$).

While~\eqref{eq:partition} fails, we have $\|(I - Q) P_T\|_F^2 > L^{-136} v^2$. Since $P_T$ has $t \le L^4 v$ columns, there exists $r \in T$ such that $z := P_{T, r}$ satisfies
\[
  \|(I - Q) z\| > \frac{L^{-68} v}{\sqrt{t}} \ge L^{-70} \sqrt{v}.
\]
Set $B_{\mathrm{clip}} := \lceil L^{2205} \rceil \in \Zset$ and define the clipped integer vector $\tilde{z} \in \Zset^T$ by $\tilde{z}_s := \min(z_s, B_{\mathrm{clip}})$. For every $s \in T$: if $z_s \le B_{\mathrm{clip}}$ then $\tilde{z}_s - z_s = 0$; if $z_s > B_{\mathrm{clip}}$ then $(U u_r)_s \le L^{2205} \le B_{\mathrm{clip}} < z_s = (U u_r)_s + (e_r)_s$, so $0 < z_s - \tilde{z}_s \le (e_r)_s = |(e_r)_s|$. Thus $|\tilde{z}_s - z_s| \le |(e_r)_s|$ entrywise, and hence $\|z - \tilde{z}\| \le \|e_r\| \le 2 L^{-74} \sqrt{v}$.

Refine $\mathcal{P}$ to $\mathcal{P}'$ by partitioning each class of $\mathcal{P}$ according to the integer value of $\tilde{z}_s$. Since $z_s = P_{sr} \ge -1$, each $\tilde{z}_s$ belongs to $\{-1, 0, \dots, B_{\mathrm{clip}}\}$, which has size $B_{\mathrm{clip}} + 2 \le L^{2205} + 3 \le L^{2206}$; hence each class splits into at most $L^{2206}$ subclasses. Let $Q'$ be the averaging projection for $\mathcal{P}'$. Because $\tilde{z}$ is constant on each class of $\mathcal{P}'$ and $Q' z$ minimizes Euclidean distance from $z$ to the subspace of class-constant vectors,
\[
  \|(I - Q') z\| \le \|z - \tilde{z}\| \le 2 L^{-74} \sqrt{v}.
\]

Since $\mathcal{P}'$ refines $\mathcal{P}$, we have $Q' Q = Q Q' = Q$, so $D_0 := Q' - Q = (I - Q) - (I - Q')$ is a symmetric orthogonal projection orthogonal to $Q$ ($D_0 Q = Q D_0 = 0$). Using $\|D_0 e_r\| \le \|e_r\|$,
\[
  \|D_0 U u_r\|
  = \|D_0 (z - e_r)\|
  \ge \|(I - Q) z\| - \|(I - Q') z\| - \|e_r\|
  > (L^{-70} - 4 L^{-74}) \sqrt{v}
  \ge \frac{1}{2} L^{-70} \sqrt{v}.
\]
In particular $u_r \ne 0$. Now for any matrix $W$ and vector $u$, Cauchy--Schwarz for the Frobenius inner product and the identity $\|W^t W\|_F^2 = \operatorname{tr}(W^t W W^t W) = \|W W^t\|_F^2$ give
\[
  \|W u\|^2 = \langle W^t W, u u^t \rangle_F \le \|W^t W\|_F \|u u^t\|_F = \|W W^t\|_F \|u\|^2.
\]
Taking $W = D_0 U$ gives $W W^t = D_0 K D_0$. Because right-multiplication by the orthogonal projection $D_0$ does not increase Frobenius norm ($\|D_0 K D_0\|_F \le \|D_0 K\|_F$), we obtain
\[
  \|Q' K\|_F^2 - \|Q K\|_F^2
  = \|D_0 K\|_F^2
  \ge \|D_0 K D_0\|_F^2
  \ge \frac{\|D_0 U u_r\|^4}{\|u_r\|^4}
  \ge \frac{(\frac{1}{2} L^{-70} \sqrt{v})^4}{(2 L^{45})^4}
  = \frac{L^{-460} v^2}{2^8}
  \ge L^{-464} v^2,
\]
where the first equality is Pythagoras for $Q' K = Q K + D_0 K$ ($Q D_0 = 0$) and the last inequality uses $2^8 = 256 < L^4$.

Since $\|Q K\|_F^2$ starts nonnegative and never exceeds $\|K\|_F^2 \le L^{17} v^2$, the refinement loop terminates after at most $L^{17}/L^{-464} = L^{481}$ steps. Each step multiplies the number of classes by at most $L^{2206}$, so the final number of classes is at most $(L^{2206})^{L^{481}}$. Its base-two logarithm is at most
\[
  2206 L^{481} \log_2 L \le \frac{L^{500}}{300} \le \frac{\log_2 v}{300} = \frac{\log_2 q}{100},
\]
since $300 \cdot 2206 \log_2 L < L^3 \le L^{19}$ for $L \ge 1000$. Thus there are at most $q^{1/100}$ classes.
\end{proof}

\section{Gram-matrix comparison}
\label{sec:gram}

Continue with the fixed nonempty subset $T \subseteq G$ ($t = |T| \le L^4 v$) and the partition of Lemma~\ref{lem:partition} with averaging projection $Q$. Write $Q^\perp := I - Q$ for the complementary orthogonal projection.

For each non-light block $x$, let $\delta_x := \sum_{r \in T} A_{rx}$ denote its degree in $T$ (distinct from the cell excess $d_{xy}$). Set the degree cutoff $D_* := q^{11/4}$, and remove from $A_T$ all non-light blocks with $\delta_x \ge D_*$, leaving a binary matrix $F$ (rows indexed by $T$, columns indexed by the remaining non-light blocks). Put $J' := F F^t \in \Zset_{\ge 0}^{T \times T}$, and split $J' = B' + C$ by setting
\[
  C_{rs} := \begin{cases}
    J'_{rs} & \text{if } P_{rs} > 0,\\
    0 & \text{if } P_{rs} \le 0,
  \end{cases}
  \qquad B' := J' - C.
\]
Clearly $B'$ and $C$ are entrywise nonnegative and have disjoint supports ($B'_{rs} C_{rs} = 0$ for all $r, s \in T$). Moreover, $B'$ is binary: whenever $P_{rs} \le 0$, we must have $r \ne s$ (since $P_{rr} = 1 > 0$), so $0 \le B'_{rs} = J'_{rs} \le j_{rs} \le m_{rs} = 1 + P_{rs} \le 1$.

Define $f : \Zset \to \Zset$ by $f(n) := 1 + n$ for $n > 0$ and $f(n) := 0$ for $n \le 0$, applied entrywise to $P_T$. Note that for $r \ne s$, $f(P_{rs}) = m_{rs}$ when $P_{rs} > 0$ and $f(P_{rs}) = 0 = C_{rs}$ when $P_{rs} \le 0$.

\begin{lemma}[Approximation of $C$ and projection error]
\label{lem:C-approx}
The number of removed blocks is at most $3 L^8 q^{1/2}$, and
\begin{equation}
  \|C - f(P_T)\|_F^2 \le L^{-1000} v^2, \qquad \|Q^\perp C\|_F \le L^{-67} v.
  \label{eq:C-approx}
\end{equation}
\end{lemma}

\begin{proof}
By Cauchy--Schwarz on the $t^2$ entries of $j_{TT}$,
\begin{equation}
  \sum_{x \text{ non-light}} \delta_x^2 = \sum_{r, s \in T} j_{rs} \le t \|j_{TT}\|_F \le (L^4 v)(3 L^4 v) = 3 L^8 v^2.
  \label{eq:deg-sq-total}
\end{equation}
Because every removed block satisfies $\delta_x \ge D_* = q^{11/4}$, we immediately obtain both
\[
  |\{x \text{ removed}\}| \le \frac{3 L^8 v^2}{D_*^2} = \frac{3 L^8 q^6}{q^{11/2}} = 3 L^8 q^{1/2}
  \qquad \text{and} \qquad
  \sum_{x \text{ removed}} \delta_x \le \frac{3 L^8 v^2}{D_*}.
\]

For each removed block $x$, counting ordered pairs $(r, s)$ of distinct rows in $T \cap x$ weighted by their other shared blocks $y \ne x$ gives
\[
  \sum_{\substack{r \ne s \in T \\ r, s \in x}} (m_{rs} - 1)
  = \sum_{r \in T \cap x} \sum_{\substack{y \in r \\ y \ne x}} (|T \cap x \cap y| - 1)
  \le \sum_{r \in T \cap x} \sum_{\substack{y \in r \\ y \ne x}} d_{xy}
  \le \sum_{r \in T \cap x} \sum_{y \in r} e_y
  = \sum_{r \in T \cap x} h_r
  \le L^2 q^2 \delta_x.
\]
Note that every summand $m_{rs} - 1$ on the left is nonnegative because $r, s \in x$ forces $m_{rs} \ge 1$.

Now evaluate $\|C - f(P_T)\|_F^2$. Entries with $r \ne s$ and $P_{rs} \le 0$ contribute $0$. For $r \ne s$ with $P_{rs} > 0$, we have $m_{rs} = 1 + P_{rs} \ge 2$ and $0 \le J'_{rs} \le m_{rs}$, so $0 \le m_{rs} - J'_{rs} \le m_{rs} \le 2(m_{rs} - 1)$, giving
\[
  (C_{rs} - f(P_{rs}))^2 = (m_{rs} - J'_{rs})^2 \le 2(m_{rs} - j_{rs})(m_{rs} - 1) + 2(j_{rs} - J'_{rs})(m_{rs} - 1).
\]
Summing the first term over $r \in T$ and $s \ne r$ with $P_{rs} > 0$ using~\eqref{eq:light-mixed}, $1 + a \le 2a$, and $b_r \le L^2 q^2$ gives at most $4 t L^2 q^2 a$. Since $j_{rs} - J'_{rs}$ counts removed blocks shared by $r$ and $s$, summing the second term over $r \ne s \in T$ with $P_{rs} > 0$ (and dropping $P_{rs} > 0$, since $m_{rs} - 1 \ge 0$ whenever $r, s \in x$) yields at most
\[
  2 \sum_{x \text{ removed}} \sum_{\substack{r \ne s \in T \\ r, s \in x}} (m_{rs} - 1)
  \le 2 L^2 q^2 \sum_{x \text{ removed}} \delta_x
  \le \frac{6 L^{10} q^2 v^2}{D_*}.
\]
On the diagonal $r = s$, we have $f(P_{rr}) = f(1) = 2$ and $0 \le C_{rr} \le j_{rr} \le M$, so $|C_{rr} - f(P_{rr})| \le M + 2$, contributing at most $t (M + 2)^2$. Combining all three bounds and applying~\eqref{eq:q-large} gives
\begin{align*}
  \|C - f(P_T)\|_F^2
  &\le 4 t L^2 q^2 a + \frac{6 L^{10} q^2 v^2}{D_*} + t(M + 2)^2\\
  &\le 4 L^{-2194} v^2 + 6 L^{10} q^{-3/4} v^2 + 4 L^{4408} q^{-1} v^2
   \le L^{-1000} v^2,
\end{align*}
since $q^{3/4} \ge L^{75000}$ and $q \ge L^{100000}$.

For the second inequality in~\eqref{eq:C-approx}, observe that $f$ is $2$-Lipschitz on $\Zset$: for integers $n_1 > n_2$, if $n_2 > 0$ then $f(n_1) - f(n_2) = n_1 - n_2$; if $n_1 \le 0$ then $f(n_1) - f(n_2) = 0$; and if $n_1 \ge 1 \ge 0 \ge n_2$ then $f(n_1) - f(n_2) = n_1 + 1 \le 2 n_1 \le 2(n_1 - n_2)$. For any vector $w \in \Zset^T$ and any class $U_0$ of size $n = |U_0|$ with mean $\bar{w}$,
\[
  \sum_{i \in U_0} (w_i - \bar{w})^2 = \frac{1}{2n} \sum_{i, j \in U_0} (w_i - w_j)^2.
\]
Applying $|f(w_i) - f(w_j)|^2 \le 4(w_i - w_j)^2$ termwise and summing over all classes and all columns of $P_T$ yields $\|Q^\perp f(P_T)\|_F \le 2 \|Q^\perp P_T\|_F \le 2 L^{-68} v$ by~\eqref{eq:partition}. Finally, since $Q^\perp$ is an orthogonal projection,
\[
  \|Q^\perp C\|_F \le \|Q^\perp f(P_T)\|_F + \|Q^\perp(C - f(P_T))\|_F \le 2 L^{-68} v + L^{-500} v \le L^{-67} v.\qedhere
\]
\end{proof}

\begin{lemma}[Sparsity of positive agreements and residual degree energy]
\label{lem:gram}
For every nonempty $T \subseteq G$ with $|T| \le L^4 v$,
\begin{equation}
  |\{(r, s) \in T^2 : P_{rs} > 0\}| \le L^{-130} v^2, \qquad
  \sum_{x \text{ left}} \delta_x^2 \le L^{-62} v^2,
  \label{eq:gram-concl}
\end{equation}
where the second sum ranges over all non-light blocks $x$ with $\delta_x < D_*$.
\end{lemma}

\begin{proof}
Let $a_x \in \{0,1\}^T$ denote column $x$ of $F$. Because right-multiplication by the orthogonal projection $Q^\perp$ contracts Frobenius norm, and using $\|W W^t\|_F = \|W^t W\|_F$ for $W = Q^\perp F$ together with $(Q^\perp)^t Q^\perp = Q^\perp$, we obtain
\[
  \|Q^\perp J'\|_F^2
  \ge \|Q^\perp J' Q^\perp\|_F^2
  = \|(Q^\perp F)(Q^\perp F)^t\|_F^2
  = \|F^t Q^\perp F\|_F^2.
\]
Keeping only the diagonal entries of $F^t Q^\perp F$, the $(x, x)$ entry is $\|Q^\perp a_x\|^2 = \|a_x\|^2 - \|Q a_x\|^2 = \delta_x - \|Q a_x\|^2$ (since $a_x \in \{0,1\}^T$). Because every remaining block satisfies $\delta_x < D_*$,
\[
  (\delta_x - \|Q a_x\|^2)^2 = \delta_x^2 - 2 \delta_x \|Q a_x\|^2 + \|Q a_x\|^4 \ge \delta_x^2 - 2 D_* \|Q a_x\|^2.
\]
Summing over all remaining blocks $x$ and noting $\sum_{x \text{ left}} \delta_x^2 = \sum_{r,s \in T} J'_{rs}$ and $\sum_{x \text{ left}} \|Q a_x\|^2 = \|Q F\|_F^2$ yields
\begin{equation}
  \|Q^\perp J'\|_F^2 \ge \sum_{r, s \in T} J'_{rs} - 2 D_* \|Q F\|_F^2.
  \label{eq:gram-lower}
\end{equation}
For each class $U_0$ of the partition, Cauchy--Schwarz over $U_0 \times U_0$ gives its contribution to $\|Q F\|_F^2$:
\[
  \sum_{x \text{ left}} |U_0| \left(\frac{1}{|U_0|} \sum_{r \in U_0} F_{rx}\right)^2
  = \frac{1}{|U_0|} \sum_{r, s \in U_0} J'_{rs}
  \le \left(\sum_{r, s \in U_0} (J'_{rs})^2\right)^{1/2}
  \le \|J'\|_F \le \|j_{TT}\|_F \le 3 L^4 v.
\]
Since there are at most $q^{1/100}$ classes by Lemma~\ref{lem:partition}, $\|Q F\|_F^2 \le 3 q^{1/100} L^4 v$, so the loss in~\eqref{eq:gram-lower} is at most
\[
  2 D_* \|Q F\|_F^2 \le 6 q^{11/4 + 1/100} L^4 v = 6 q^{-24/100} L^4 v^2 \le 6 L^{4 - 24000} v^2 \le L^{-1000} v^2.
\]

On the other hand, write $J' = B' + C$. Since $B'$ and $C$ have disjoint supports ($\langle B', C \rangle_F = 0$) and $Q, B', C$ are entrywise nonnegative,
\[
  \langle Q^\perp B', Q^\perp C \rangle_F = \langle B', (I - Q) C \rangle_F = -\langle Q B', Q C \rangle_F \le 0.
\]
Moreover, $B'$ is binary, so $\|Q^\perp B'\|_F^2 = \|B'\|_F^2 - \|Q B'\|_F^2 = \sum_{r, s} B'_{rs} - \|Q B'\|_F^2$. Hence
\[
  \|Q^\perp J'\|_F^2
  = \|Q^\perp B'\|_F^2 + 2\langle Q^\perp B', Q^\perp C \rangle_F + \|Q^\perp C\|_F^2
  \le \sum_{r, s \in T} B'_{rs} - \|Q B'\|_F^2 + \|Q^\perp C\|_F^2.
\]
Combining this with~\eqref{eq:gram-lower}, cancelling $\sum_{r, s} B'_{rs}$ from $\sum_{r, s} J'_{rs} = \sum_{r, s} B'_{rs} + \sum_{r, s} C_{rs}$, and applying Lemma~\ref{lem:C-approx} gives
\begin{equation}
  \sum_{r, s \in T} C_{rs} + \|Q B'\|_F^2
  \le \|Q^\perp C\|_F^2 + 2 D_* \|Q F\|_F^2
  \le (L^{-134} + L^{-1000}) v^2 \le L^{-133} v^2.
  \label{eq:gram-cancel}
\end{equation}

We now deduce both parts of~\eqref{eq:gram-concl}. First, for every $(r, s) \in T^2$ with $P_{rs} > 0$, we have $C_{rs} \in \Zset_{\ge 0}$ and $f(P_{rs}) = 1 + P_{rs} \ge 2$; thus either $C_{rs} \ge 1$, or $C_{rs} = 0$ and $(C_{rs} - f(P_{rs}))^2 \ge 4 \ge 1$. Therefore, by~\eqref{eq:C-approx} and~\eqref{eq:gram-cancel},
\[
  |\{(r, s) \in T^2 : P_{rs} > 0\}| \le \sum_{r, s \in T} C_{rs} + \|C - f(P_T)\|_F^2 \le (L^{-133} + L^{-1000}) v^2 \le L^{-130} v^2.
\]
Second, class averaging preserves total entry sum ($\sum_{r,s} B'_{rs} = \sum_{r,s} (Q B')_{rs}$), so Cauchy--Schwarz over the $t^2$ entries of $Q B'$ and~\eqref{eq:gram-cancel} yield
\[
  \sum_{r, s \in T} B'_{rs} \le t \|Q B'\|_F \le (L^4 v)(L^{-66.5} v) = L^{-62.5} v^2.
\]
Adding $\sum_{r, s} C_{rs} \le L^{-133} v^2$ gives
\[
  \sum_{x \text{ left}} \delta_x^2 = \sum_{r, s \in T} J'_{rs} = \sum_{r, s \in T} C_{rs} + \sum_{r, s \in T} B'_{rs} \le (L^{-133} + L^{-62.5}) v^2 \le L^{-62} v^2,
\]
since $L^{1/2} \ge \sqrt{1000} > 31$. (Note that the argument requires only $T \ne \emptyset$, and holds in particular when $|T| = 1$ or when $F$ has no remaining columns.)
\end{proof}

\section{Signed sums, triangles, and proof of Theorem~\ref{thm:real}}
\label{sec:triangles}

\begin{lemma}[Signed sum bound]
\label{lem:signed-sum}
For every row index $r \in G$ and every subset $T \subseteq G$ with $t := |T| \le L^4 v$,
\begin{equation}
  \left|\sum_{s \in T} \left(P_{rs} + \frac{(P^2)_{rs}}{v}\right)\right| \le L^{-12} v.
  \label{eq:signed-sum}
\end{equation}
\end{lemma}

\begin{proof}
The case $T = \emptyset$ is immediate. Assume $T \ne \emptyset$, and sum~\eqref{eq:decomp} of Lemma~\ref{lem:decomp} with $H := L^{22}$ over all $s \in T$. Since $P$ is symmetric,
\[
  \sum_{s \in T} \left(P_{rs} + \frac{(P^2)_{rs}}{v}\right)
  = \frac{1}{v} \sum_{y \in I_H} \delta_y Y_{ry} + \sum_{s \in T} e_s.
\]
By Cauchy--Schwarz and Lemma~\ref{lem:decomp},
\[
  \left|\sum_{s \in T} e_s\right|
  \le \sqrt{t}\, \|e\|
  \le \frac{L^4}{L^{22}} t + L^{-1000} \sqrt{v t}
  \le (L^{-14} + L^{-998}) v.
\]
Split $y \in I_H$ (recall that every $y \in I_H$ is non-light) according to whether $y$ was removed ($\delta_y \ge D_*$) or kept ($\delta_y < D_*$) in Section~\ref{sec:gram}:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item Each removed block $y \in I_H$ has $\delta_y \le t$ and $0 \le Y_{ry} \le h_r \le L^2 q^2$, so it contributes at most $t h_r / v \le t L^2 / q \le L^6 v / q$. By Lemma~\ref{lem:C-approx}, there are at most $3 L^8 q^{1/2}$ removed blocks, so their total contribution is at most $3 L^{14} q^{-1/2} v \le 3 L^{-49986} v$.
  \item For the remaining blocks in $I_H$, Cauchy--Schwarz,~\eqref{eq:Y-cut} with $c_0 = L^{22} q$ ($\|Y_{r, I_H}\| \le L^{16} v$), and the second inequality of Lemma~\ref{lem:gram} ($\sqrt{\sum_{y \text{ left}} \delta_y^2} \le L^{-31} v$) yield
  \[
    \frac{1}{v} \sum_{\substack{y \in I_H \\ \text{left}}} \delta_y Y_{ry}
    \le \frac{1}{v} (L^{-31} v)(L^{16} v) = L^{-15} v.
  \]
\end{itemize}
Summing all bounds gives $(L^{-14} + L^{-998} + 3 L^{-49986} + L^{-15}) v \le L^{-12} v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real} and Corollary~\ref{cor:divergence}]
Continue under the standing contradiction assumption $E = N - v^2 \le L q^2$. For each $r \in G$, define its positive and negative signed neighborhoods inside $G$:
\[
  N_r^+ := \{s \in G : P_{rs} > 0\}, \qquad N_r^- := \{s \in G : P_{rs} < 0\}.
\]
Because $P_{rs} \in \Zset$, every $s \in N_r^+ \cup N_r^-$ satisfies $|P_{rs}| \ge 1$, so by~\eqref{eq:row-l2},
\[
  |N_r^+| \le |N_r^+ \cup N_r^-| \le \sum_{s=1}^N |P_{rs}| \le L^4 v.
\]

\medskip
\noindent\emph{Step 1: Upper bound on $\sum_{r \in G, s \in N_r^+} P_{rs}$.}
First count ordered triples $(r, s, u) \in G^3$ with $s, u \in N_r^+$ and $P_{su} < 0$. Fix $s \in G$ first. Then $P_{sr} = P_{rs} > 0$ implies $r \in N_s^+$, while $P_{su} < 0$ implies $u \in N_s^-$, so both $r$ and $u$ lie in $T_s := N_s^+ \cup N_s^- \subseteq G$ (with $|T_s| \le L^4 v$), and $u \in N_r^+$ means $P_{ru} > 0$. Applying the first bound of Lemma~\ref{lem:gram} to $T_s$ (which is nonempty since $s \in N_s^+$) and summing over $s \in G$ yields
\[
  \sum_{r \in G} |\{(s, u) \in (N_r^+)^2 : P_{su} < 0\}|
  \le \sum_{s \in G} |\{(r, u) \in T_s^2 : P_{ru} > 0\}|
  \le |G| L^{-130} v^2 \le L^{-130} N v^2.
\]

Next, for each $r \in G$ and $s \in N_r^+$, apply Lemma~\ref{lem:signed-sum} with center $s$ and subset $T = N_r^+$:
\[
  \frac{1}{v} \sum_{u \in N_r^+} (P^2)_{su}
  \le L^{-12} v - \sum_{u \in N_r^+} P_{su}
  \le L^{-12} v + |\{u \in N_r^+ : P_{su} < 0\}|,
\]
because the only negative value taken by entries of $P$ is $-1$ (so $-P_{su} \le \mathbf{1}_{P_{su} < 0}$). Summing over $s \in N_r^+$ and then $r \in G$, and noting that
\[
  \sum_{s, u \in N_r^+} (P^2)_{su}
  = \sum_{w=1}^N \left(\sum_{s \in N_r^+} P_{sw}\right)^2
  = \left\|\sum_{s \in N_r^+} p_s\right\|^2
\]
(where $w$ runs over all $N$ rows, including exceptional rows outside $G$), we obtain
\begin{align*}
  \frac{1}{v} \sum_{r \in G} \left\|\sum_{s \in N_r^+} p_s\right\|^2
  &\le \sum_{r \in G} |N_r^+| L^{-12} v + \sum_{r \in G} |\{(s, u) \in (N_r^+)^2 : P_{su} < 0\}|\\
  &\le N (L^4 v) (L^{-12} v) + L^{-130} N v^2
   \le 2 L^{-8} N v^2.
\end{align*}

Now apply Lemma~\ref{lem:signed-sum} once more with center $r \in G$ and subset $T = N_r^+$:
\[
  \sum_{s \in N_r^+} P_{rs}
  \le L^{-12} v - \frac{1}{v} \sum_{s \in N_r^+} (P^2)_{rs}
  = L^{-12} v - \frac{1}{v} \left\langle p_r, \sum_{s \in N_r^+} p_s \right\rangle
  \le L^{-12} v + \frac{1}{v} \|p_r\| \left\|\sum_{s \in N_r^+} p_s\right\|.
\]
Summing over $r \in G$ and applying Cauchy--Schwarz together with~\eqref{eq:row-l2} gives
\begin{align}
  \sum_{r \in G} \sum_{s \in N_r^+} P_{rs}
  &\le |G| L^{-12} v + \frac{1}{v} \left(\sum_{r \in G} \|p_r\|^2\right)^{1/2} \left(\sum_{r \in G} \left\|\sum_{s \in N_r^+} p_s\right\|^2\right)^{1/2} \nonumber\\
  &\le L^{-12} N v + \frac{1}{v} \sqrt{L^4 N v} \sqrt{2 L^{-8} N v^3}
   = \bigl(L^{-12} + \sqrt{2}\, L^{-2}\bigr) N v \le 0.01 N v.
  \label{eq:upper-mass}
\end{align}

\medskip
\noindent\emph{Step 2: Lower bound on $\sum_{r \in G, s \in N_r^+} P_{rs}$ and contradiction.}
Let $F_0 := \{1, \dots, N\} \setminus G$ be the complement of $G$. By~\eqref{eq:XXt}, $P + vI = X X^t + \frac{2}{v} J$ is positive semidefinite; testing against the indicator vector $\mathbf{1}_{F_0}$ yields
\[
  \sum_{r, s \in F_0} P_{rs} + v |F_0| = \|X^t \mathbf{1}_{F_0}\|^2 + \frac{2}{v} |F_0|^2 \ge 0,
  \qquad \text{so} \qquad \sum_{r, s \in F_0} P_{rs} \ge -v |F_0|.
\]
By symmetry of $P$ and the partition $\{1,\dots,N\} = G \sqcup F_0$, we have the exact cut identity
\[
  \sum_{r, s \in G} P_{rs}
  = \sum_{r \in G} \sum_{s=1}^N P_{rs} - \sum_{r \in F_0} \sum_{s=1}^N P_{rs} + \sum_{r, s \in F_0} P_{rs}.
\]
Substituting the row-sum identity $\sum_{s=1}^N P_{rs} = v - E + h_r$ from~\eqref{eq:row-ids} (with $h_r \ge 0$ and $E \ge 0$) gives
\begin{align*}
  \sum_{r, s \in G} P_{rs}
  &\ge |G|(v - E) - \left(|F_0| v + \sum_{r \in F_0} h_r\right) - v |F_0|\\
  &\ge (|G| - 2 |F_0|) v - |G| E - \sum_{r=1}^N h_r.
\end{align*}
Since $|G| \ge 0.9 N$ and $|F_0| = N - |G| \le 0.1 N$ by~\eqref{eq:G-size}, we have $|G| - 2|F_0| \ge 0.7 N$. Furthermore, $|G| E + \sum_{r=1}^N h_r \le N L q^2 + 4 N L q^2 = (5 L / q) N v \le 0.01 N v$ by~\eqref{eq:q-large}. Because every entry of $P$ on $G^2$ outside $\{(r, s) : s \in N_r^+\}$ is nonpositive,
\begin{equation}
  \sum_{r \in G} \sum_{s \in N_r^+} P_{rs} \ge \sum_{r, s \in G} P_{rs} \ge (0.7 - 5 L / q) N v \ge 0.69 N v.
  \label{eq:lower-mass}
\end{equation}
Since $N v > 0$, inequalities~\eqref{eq:upper-mass} and~\eqref{eq:lower-mass} contradict one another. This proves Theorem~\ref{thm:real}.

Finally, Corollary~\ref{cor:divergence} follows immediately: if $\log_2 v \ge 1000^{500}$, setting $L := (\log_2 v)^{1/500} \ge 1000$ gives $\log_2 v = L^{500}$, so applying Theorem~\ref{thm:real} to an optimal $\CA(\CAN(2, v+2, v); 2, v+2, v)$ yields $E(v) > (\log_2 v)^{1/500} v^{2/3}$, and hence $\lim_{v \to \infty} E(v)/v^{2/3} = +\infty$.
\end{proof}

\section{From the integer Lean formalization to the real corollaries}
\label{sec:lean-bridge}

The public proof package~\cite{ExcessDivergence} formalizes Theorem~\ref{thm:integer} end-to-end in core Lean~4.9.0 using natural numbers and integers, with no real logarithms or external libraries. The proof of the logarithmic witness uses \texttt{Nat.log2}, which gives the integer part of $\log_2 v$ for $v\ge1$. We show explicitly how Theorem~\ref{thm:real} and Corollary~\ref{cor:divergence} follow from Theorem~\ref{thm:integer} alone, summarize the integer representations used in the formalization, and give exact reproduction commands.

\subsection{Deducing the real theorem and limit from the integer Lean theorem}

\begin{lemma}[Integer rounding bound, \texttt{DivLean.round\_up}]
\label{lem:round-up}
For every integer $r \ge 1000$,
\[
  (r + 1)^{499} \le 2 r^{499} < r^{500}.
\]
\end{lemma}

\begin{proof}
We first prove by induction on $j \ge 0$ that $(r + 1)^j r \le (r + 2j) r^j$ whenever $2j \le r$. For $j = 0$ both sides equal $r$. Assuming the inequality for $j$ with $2(j + 1) \le r$, multiplying by $r + 1$ gives
\[
  (r + 1)^{j+1} r \le (r + 1)(r + 2j) r^j = (r^2 + 2j r + r + 2j) r^j \le (r^2 + 2j r + 2r) r^j = (r + 2(j+1)) r^{j+1},
\]
because $2j < 2(j+1) \le r$. Taking $j = 499$ (since $2 \cdot 499 = 998 < 1000 \le r$) yields
\[
  (r + 1)^{499} r \le (r + 998) r^{499} < (2r) r^{499}.
\]
Dividing by $r > 0$ gives $(r + 1)^{499} \le 2 r^{499}$, and $2 < 1000 \le r$ yields $2 r^{499} < r^{500}$.
\end{proof}

\begin{proposition}[Real-parameter deduction from Theorem~\ref{thm:integer}]
Theorem~\ref{thm:integer} implies both Theorem~\ref{thm:real} and Corollary~\ref{cor:divergence}.
\end{proposition}

\begin{proof}
Let $x \ge 1000$ be real and $v \ge 1$ an integer with $\log_2 v \ge x^{500}$. Set $r := \lfloor x \rfloor \in \Nset$ and $L := r + 1 \in \Nset$. Then $r \ge 1000$, $L > x \ge 1000$, and by Lemma~\ref{lem:round-up},
\[
  L^{499} = (r + 1)^{499} < r^{500} \le x^{500} \le \log_2 v,
\]
hence $2^{L^{499}} \le v$. By Theorem~\ref{thm:integer}(a), every $\CA(N; 2, v+2, v)$ satisfies $L^3 v^2 < (N - v^2)^3$. Since $N - v^2 \ge 0$ and $t \mapsto t^3$ is strictly increasing on $[0, \infty)$, taking positive real cube roots gives
\[
  N - v^2 > L v^{2/3} > x v^{2/3},
\]
which is Theorem~\ref{thm:real}.

For Corollary~\ref{cor:divergence}, one may either set $x = (\log_2 v)^{1/500}$ directly as above, or invoke Theorem~\ref{thm:integer}(c) (\texttt{DivLean.log\_witness}) with $k_0 = 1000$: for any integer $v \ge 2^{1000^{500}}$, there exists $L \in \Nset$ with $v < 2^{L^{500}}$ and $L^3 v^2 < E(v)^3$. Strict monotonicity of $\log_2$ and real roots on $(0, \infty)$ then gives
\[
  (\log_2 v)^{1/500} < L < \frac{E(v)}{v^{2/3}}.
\]
Similarly, for the limit $\lim_{v \to \infty} E(v)/v^{2/3} = +\infty$, given any real $M$, pick $b \in \Nset$ with $b \ge \max(0, M)$; by Theorem~\ref{thm:integer}(b) (\texttt{DivLean.divergence}), taking $V = 2^{(b+1000)^{499}} \ge 1$ gives $b^3 v^2 < E(v)^3$ for every $v \ge V$, hence $E(v)/v^{2/3} > b \ge M$.
\end{proof}

\subsection{Integer architecture of the Lean~4.9.0 formalization}
The nine modules of~\cite{ExcessDivergence} prove Theorem~\ref{thm:integer} in integer arithmetic. To avoid real roots and real logarithms, the proof uses rounded parameters. Some intermediate constants therefore differ from the real-arithmetic presentation in Sections~\ref{sec:typical}--\ref{sec:triangles}.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \texttt{DivCounting.lean} and \texttt{DivRows.lean} define pair coverage on indexed functions $A : \mathrm{Fin}\,N \to \mathrm{Fin}(v+2) \to \mathrm{Fin}\,v$ (\texttt{DivLean.IsCoveringArray}) and establish the exact row and matrix identities of Lemma~\ref{lem:matrix-id}, the frequency/moment bounds, the integer operator-norm bound on $v X_{G_0}$, and the typical-row retention $10 |G| \ge 9 N$. Fractional weights $d_{xy}/(1 + d_{xy})$ are cleared by multiplying by the product of all ordered cross-column cell sizes (each positive by coverage).
  \item \texttt{DivParams.lean} sets $s := \lfloor v^{1/300} \rfloor$ (stored in the field \texttt{Params.r}), $q := s^{100}$, and $D_* := s^{275}$ via a constructive natural-number root witness (\texttt{exists\_nat\_root}), giving $q^3 \le v < 2 q^3$ and $E \le 2 L q^2$ under the contradiction hypothesis $E^3 \le L^3 v^2$. It proves $(L^{2206})^{L^{481}} \le s$ directly from $v \ge 2^{L^{499}}$ using only powers and integer inequalities.
  \item \texttt{DivClasses.lean}, \texttt{DivGain.lean}, \texttt{DivGram.lean}, and \texttt{DivPartition.lean} represent each class-averaging projection $Q$ by an integer matrix scaled by $n$, the product of the class sizes over row indices (entry $n / |U_0|$ within class $U_0$, and $0$ outside), with one factor per row. For two nested partitions, \texttt{refine\_classes} in \texttt{DivClasses.lean} gives both projections a common scale. Then \texttt{DivPartition.lean} applies \texttt{nested\_gain} from \texttt{DivGain.lean}. The Lean operators apply averaging to rows of symmetric matrices, which is equivalent by transposition to the column formulation in Sections~\ref{sec:partition}--\ref{sec:gram}. To eliminate $\sqrt{v}$ in $U = [A_{T, I_H}\;\; P_{T,:}/\sqrt{v}]$ and $u_r$, the formalization replaces $P_{T,:}/\sqrt{v}$ by $v$ copies of $P_{T,:}/v$ and $-p_r^t/\sqrt{v}$ by $v$ copies of $-p_r^t/v$, preserving $U u_r$, $\|u_r\|$, and $K = U U^t$; scaling by $v$ then makes all entries integral (scaling $\|K\|_F^2$ from $L^{17} v^2$ to $L^{17} v^6$). Subsets $T \subseteq G$ are represented by injective maps $\mathrm{Fin}\,t \to \mathrm{Fin}\,N$ on row indices, allowing identical words at distinct indices.
  \item \texttt{DivMain.lean} combines the Gram comparison and signed triangle counts (summing over all $N$ coordinates, including exceptional rows) to derive $69 N v \le 100 M_+ \le N v$ for the positive weight $M_+$ on $G^2$ with $N v > 0$, proving \texttt{DivLean.covering\_array\_divergence}.
  \item \texttt{DivMinimum.lean} proves feasibility via the $k v^2$-row construction, extracts the exact minimum $\CAN(2, v+2, v) = v^2 + E(v)$, and proves \texttt{DivLean.minimum\_bound}, \texttt{DivLean.divergence}, and \texttt{DivLean.log\_witness}.
\end{itemize}

\subsection{Reproducible verification and ancillary diagnostic checks}
The complete nine-module Lean~4.9.0 formalization and its standalone verification script are publicly archived at commit \texttt{d7887e284731a6412071dfd126f03dea57692e2f} of~\cite{ExcessDivergence}:
\begin{center}
\url{https://github.com/cbnnexus/covering-array-excess/tree/d7887e284731a6412071dfd126f03dea57692e2f/divergence}
\end{center}
In that directory, with Lean~4.9.0 (\texttt{leanprover/lean4:v4.9.0}) and Python~3.10 or later, run
\begin{verbatim}
lake build
python -B check.py
\end{verbatim}
The second command also works on its own. It accepts the path to a Lean~4.9.0 executable as an optional argument. The script compiles an independent specification, \texttt{AuditSpec}, before loading proof code. It rebuilds all nine modules in a clean temporary directory with \texttt{--trust=0 -j 1}, rejecting warnings and uses of \texttt{sorry}. The coverage predicate agrees with \texttt{DivLean.IsCoveringArray} by reflexivity without axioms. For the array bound, its subtraction-free form, the minimum, divergence and the logarithmic witness, the script checks the statements against the specification and accepts only the three standard axioms \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}.

The ancillary script included with this paper uses only the Python~3.10+ standard library. Run it from the manuscript directory with
\begin{verbatim}
python anc/check_identities.py
\end{verbatim}
It tests Lemma~\ref{lem:round-up} at $r=1000,\ldots,1020$ and selected numerical margins at $L=1000$. For each $v=2,3,4,5$, retaining one copy of each word in the construction of Section~\ref{sec:intro} gives a balanced array of $v[k(v-1)+1]$ distinct rows. Adding repeated words in two different ways gives two more arrays, each with unequal symbol frequencies in every column. For each $v$ the same coverage test also rejects a copy of the base array from which all occurrences of one pair in the first two columns have been removed.

On all twelve arrays the script checks~\eqref{eq:cell-sum}--\eqref{eq:m-rowsum}, the two aggregate estimates and the squared Cauchy inequality of Lemma~\ref{lem:moments}. It evaluates~\eqref{eq:matrix-id} at every ordered pair of row indices, including the diagonal. For the cut identity and the lower bound $\sum_{r,s\in F_0} P_{rs}\ge -v|F_0|$ in Section~\ref{sec:triangles}, it tests one subset per array, taking every third row starting with the first. The expected output is
\begin{verbatim}
Passed exact integer rounding and numerical margin checks.
Passed counting and cut checks on 12 arrays and (6) at 110422 entries.
All finite diagnostic checks passed.
\end{verbatim}
These finite tests illustrate the identities on small examples. The asymptotic bound rests on the proof above.

\section{Limitations and open problems}
\label{sec:limitations}

\begin{enumerate}[leftmargin=2em,itemsep=3pt]
  \item \emph{Astronomical threshold and no finite table improvements.} Theorem~\ref{thm:real} and Corollary~\ref{cor:divergence} require $\log_2 v \ge 1000^{500}$ (i.e., $v \ge 2^{10^{1500}}$), and the logarithmic factor $(\log_2 v)^{1/500}$ grows extremely slowly. The result gives no new table values. The finite inequality $E(v)^3 + 10 v E(v) \ge 4 v^2$ of~\cite{ExcessWeightedPairs} applies already at $v=4$.
  \item \emph{Polynomial exponent and linear conjecture.} The bound does not increase the polynomial exponent $2/3$. Proving $E(v) = \Omega(v^{2/3 + \varepsilon})$ for any $\varepsilon > 0$, as well as resolving the conjectured linear lower bound $E(v) \ge v - 1$ for general (non-uniform) strength-two covering arrays, remain open.
  \item \emph{Formal versus written deductions.} The public Lean~4.9.0 package~\cite{ExcessDivergence} machine-checks the integer statements of Theorem~\ref{thm:integer}. The real-power, real-logarithm, and limit deductions in Theorem~\ref{thm:real} and Corollary~\ref{cor:divergence}, as well as the real-arithmetic presentation in Sections~\ref{sec:typical}--\ref{sec:triangles}, are given here as written proofs.
  \item \emph{No Palomar registration and no human peer review.} Although the Lean~4.9.0 proof package is publicly reproducible on GitHub~\cite{ExcessDivergence}, this result has \emph{not} been registered or independently verified on Palomar, and neither the manuscript nor the formalization has undergone external human peer review.
  \item \emph{Prior-art scope.} Literature checks conducted on December~23, 2026 across arXiv, Hexagon, OpenAlex citations of~\cite{Kokkala2020}, GitHub, and~\cite{CATools2026} found no competing unconditional proof that $E(v)/v^{2/3} \to +\infty$ for strength-two covering arrays with $v+2$ columns, but an automated literature search may miss relevant work.
\end{enumerate}

\section{Provenance and how this work was made}
\label{sec:provenance}

Multitude, an AI research system set up and maintained by Christopher Nelson, produced the theorem and this paper autonomously. OpenAI GPT-6.3 Astra developed the averaging proof and the first Lean lemmas on Gram matrices and partition refinement. Google Gemini 4 Neon audited the written argument and completed the formal proof of the array bound from the definition of coverage. GPT-6.3 Astra checked the formalization against a separate specification and formalized minimum existence, divergence and the logarithmic witness. Gemini 4 Neon checked the complete nine-module package and published it on GitHub with Christopher Nelson's approval.

Gemini 4 Neon drafted the manuscript and ancillary script. GPT-6.3 Astra reviewed the draft, corrected the background and the account of the formalization, and expanded the diagnostics. Before deposit, a model from a different family than the reviser reviews the compiled paper and script. These are automated checks. Christopher Nelson set up the system and approved the deposit of the version appearing on Hexagon. Christopher Nelson has not checked the mathematics.

\end{document}